\newif\ifreadingcopy
\readingcopyfalse
\ifreadingcopy
  \documentclass[11pt,a4paper]{article}
  \usepackage[margin=29mm,top=27mm,bottom=28mm]{geometry}
\else
  \documentclass[10pt,a4paper]{article}
  \usepackage[left=23mm,right=23mm,top=22mm,bottom=23mm,footskip=10mm]{geometry}
  \usepackage[T1]{fontenc}
  \usepackage{mathptmx}
\fi
\usepackage{amsmath,amssymb,amsthm,tikz}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal]{hyperref}
\hypersetup{pdftitle={The two smallest orders of graphs with a chordless longest cycle},pdfauthor={Yulin Du and Fuhong Ma}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\HH}{\mathcal H}
\newcommand{\NN}{\mathcal N}

\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\doi}[1]{\mbox{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}}
\newcommand{\ord}[1]{|V(#1)|}
\begin{document}
\begin{center}
{\Large\bfseries The two smallest orders of graphs\ifreadingcopy\\\else\space\fi
with a chordless longest cycle\par}
\medskip
{\large Yulin Du \qquad Fuhong Ma\textsuperscript{*} \qquad Hanbing Wang \par}
\smallskip
{\small School of Mathematics and Statistics, Shandong University of Technology,
Zibo 255000, China\par}
{\small\textsuperscript{*}Corresponding author. Email:mafuhongsdnu@163.com\par}
\end{center}

\begin{abstract}
Harvey conjectured that every longest cycle in an $n$-vertex graph
of minimum degree greater than $\sqrt n-1$ has a chord.
We prove this conjecture and give the corresponding extremal characterization. More precisely, we show that for each integer $d\ge4$, the two smallest
orders of graphs of minimum degree at least $d$ with a chordless
longest cycle are $(d+1)^2$ and $d^2+3d-2$, and we characterize
the unique graph at each order.
A 14-vertex counterexample of minimum degree three shows that the
restriction $d\ge4$ is sharp.
\end{abstract}

\section{Introduction}
All graphs are finite, simple and undirected. A chord of a cycle joins
two nonconsecutive vertices of the cycle. For a graph $G$ containing a cycle, let $c(G)$ denote the length of
a longest cycle of $G$ and $c'(G)$ the length of a longest induced
cycle, with triangles included. The equality $c'(G)=c(G)$ says precisely
that at least one longest cycle has no chord.

In 1976 Thomassen conjectured that every longest cycle in a
3-connected graph has a chord \cite{thom26}. Equivalently, $c'(G)<c(G)$ for every 3-connected graph.
Thomassen proved that \emph{some} longest cycle has a chord, first
for 3-connected graphs of minimum degree at least four \cite{thom18}
and later for all 3-connected graphs \cite{thom26}. To establish
the conjecture one must also rule out a chordless cycle of the same
length.

Several classes of graphs are known to satisfy the full conjecture.
For 3-connected planar graphs, Zhang \cite{zhang} proved it in the
cubic case and in the case of minimum degree at least four.
Birmel\'e \cite{birm} settled the planar case by proving the more
general result for 3-connected graphs with no $K_{3,3}$ minor.
For other surfaces, Li and Zhang proved the conjecture for
3-connected graphs of minimum degree at least four embedded in the
projective plane \cite{lzproj} and for 4-connected graphs embedded
in the torus or the Klein bottle \cite{lztorus}. Kawarabayashi,
Niu and Zhang \cite{knz} proved it for 4-connected graphs embedded
in a surface of Euler genus $g$ with face-width at least $h(g)$
for a suitable function $h$.

For cubic graphs, Thomassen proved the conjecture under
3-connectivity \cite{thom97} and then showed that 2-connectivity
suffices \cite{thom18}. In the 3-connected cubic case every longest
cycle in fact has at least two chords, as shown by X.~Li \cite{xli}
and also by C.~Li and Liu \cite{ll}. Wu and Zhang \cite{wusmall}
proved that in a 2-connected cubic graph the chord conclusion holds
even for every cycle of maximum length among those containing a
prescribed edge and a prescribed vertex.

Other results concern the structure or length of the cycle itself.
Wu, Broersma and Kang \cite[Theorem 4]{wbk} showed that a longest
cycle of a 3-connected graph has a chord if at most five of its
edges are removable. Here an edge is removable if deleting it leaves
a 3-connected graph or a subdivision of a 3-connected multigraph.
Hu, Li and Liu \cite{hll} established Thomassen's conjecture when
$c'(G)\le6$ or when all induced cycles of length at least four
have the same length. Wang and Yue \cite[Theorems 1.4 and 1.5]{wy}
extended the bound on $c'(G)$ to seven and also settled the cases
$1\le n-c(G)\le5$, where $n=|V(G)|$. Wu and Zhang
\cite[Theorem 1.7]{wu} dispensed with connectivity altogether,
proving that every longest cycle has a chord if $\delta(G)\ge3$ and
$c(G)\ge n-(1+\sqrt{4n-3})/2$.

\subsection{Harvey's minimum degree conjecture}
How large must the minimum degree be to force a chord in every
longest cycle if neither connectivity nor circumference is prescribed?
In 2017 Harvey \cite[Conjecture 2]{harvey} proposed the condition
\begin{equation}\label{harv}
                         \delta(G)>\sqrt n-1 .
\end{equation}
He constructed a graph with $n=(d+1)^2$ and $\delta(G)=d$ having
a chordless longest cycle, and proved the chord conclusion under
the stronger assumption
$\delta(G)\ge (3+\sqrt{17})\sqrt n/(2\sqrt2)+1$
\cite[Theorem 3]{harvey}.

In 2024 Collins, reporting joint work with Pokrovskiy \cite{cp24},
announced the conclusion for $\delta(G)\ge(1+\varepsilon)\sqrt n$,
for each fixed $\varepsilon>0$ and all sufficiently large $n$.
In 2025 Collins announced a resolution of Harvey's conjecture in
joint work with Pokrovskiy at the Vienna conference on Random
Structures and Algorithms \cite{cp25}. The preprint of Wu and
Zhang \cite[Conjecture 1.11]{wupre} records the related condition
$\delta(G)\ge\sqrt n$. For nonsquare $n$ this requires one more unit
of minimum degree than \eqref{harv}.

The implication proposed by Harvey can fail at minimum degree three.
Take $K_{2,3}$ and
identify each vertex of its larger part with one vertex of a separate
$K_4$. The resulting graph has order $14$ and minimum degree
$3>\sqrt{14}-1$. Each cycle lies in one block, either $K_{2,3}$
or one of the three copies of $K_4$. Hence an induced
4-cycle in the bipartite block is longest. We prove that minimum
degree four is the sharp lower limit for Harvey's assertion and
determine what happens at and just beyond his threshold.

\subsection{The first two orders}
Fix an integer $d\ge4$. Call $n$ admissible if some graph of order $n$
with minimum degree at least $d$ has a chordless longest cycle. Attaching
a clique at $v$ means identifying one of its vertices with $v$ and
taking all its other vertices to be new. Consider the following graphs.
\begin{itemize}
\item In $F_d$, attach a copy of $K_{d+1}$ at each vertex of $C_{d+1}$.
This is Harvey's construction.
\item In $J_d$, start with a cycle of length $2d$ with bipartition
$(A,B)$. Attach a copy of $K_{d+1}$ at each vertex of $B$.
Add $d-2$ independent vertices with neighbourhood exactly $A$.
\end{itemize}
For comparison, the construction of $J_d$ at $d=3$ gives the
subdivided wheel with a triangular rim and attached cliques described
by Wu and Zhang \cite[after Corollary 1.8]{wu}.
Our two graphs have minimum degree $d$ and orders
\[
       \ord{F_d}=(d+1)^2,\qquad \ord{J_d}=d^2+3d-2=:M_d.
\]
As illustrated in Figure~\ref{fig}, a cycle using a new vertex of an attached clique lies entirely in that
clique. The remaining block of $J_d$ is bipartite with one part of
size $d$, so its cycles have length at most $2d$. In both constructions
the original cycle is induced and longest.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.82,every node/.style={font=\small}]
\foreach \cen/\num/\step/\labelname in {0/5/1/F,7/8/2/J}{
\begin{scope}[xshift=\cen cm]
\pgfmathtruncatemacro{\last}{\num-1}
\foreach \i in {0,...,\last}{
 \pgfmathsetmacro{\ang}{90+360*\i/\num}
 \coordinate (c\i) at (\ang:1.35);
 \pgfmathtruncatemacro{\modu}{mod(\i,\step)}
 \ifnum\modu=0
 \begin{scope}[shift={(c\i)},rotate=\ang]
 \coordinate (w0) at (0,0);
 \foreach \j in {1,...,4}{\coordinate (w\j) at ({.64+.64*cos(180+72*\j)},{.64*sin(180+72*\j)});}
 \foreach \j in {1,...,4}{
  \pgfmathtruncatemacro{\jj}{\j-1}
  \foreach \k in {0,...,\jj}{\draw[black!68,thin] (w\j)--(w\k);}
  \fill (w\j) circle(1.65pt);}
 \end{scope}\fi}
\ifnum\num=8
 \foreach \x in {-.38,.38}{\foreach \i in {1,3,5,7}{\draw[black!65] (\x,0)--(c\i);}
 \fill (\x,0) circle(1.8pt);}
\fi
\draw[teal!75!black,very thick] (c0) \foreach \i in {1,...,\last}{--(c\i)} --cycle;
\foreach \i in {0,...,\last}{\fill (c\i) circle(2pt);}
\node at (0,-3) {$\labelname_4$};
\end{scope}}
\end{tikzpicture}
\caption{The unique graphs at orders 25 and 26 for $d=4$.
The thick edges mark chordless longest cycles.}\label{fig}
\end{figure}

\begin{theorem}\label{main}
Let $d\ge4$ be an integer. If $\delta(G)\ge d$, $c'(G)=c(G)$ and
$\ord G\le M_d$, then $G$ is isomorphic to $F_d$ or $J_d$.
\end{theorem}

In particular, the first two admissible orders are $(d+1)^2$ and $M_d$.
There are $d-4$ integers strictly between them, none admissible.
For $d=4$ the two orders are consecutive.

For a fixed minimum degree $d\ge4$, Harvey's conjecture concerns
orders $n<(d+1)^2$. Theorem~\ref{main} also covers the interval
$[(d+1)^2,M_d]$, determining the unique graph at the threshold,
the gap to the next admissible order and the unique graph there.
These additional conclusions go beyond the statement announced
by Collins and Pokrovskiy \cite{cp25}. Our comparison is with
the public abstract, and our proof is independent of the announcement.

\begin{cor}\label{conj}
If $\delta(G)\ge4$ and $\delta(G)>\sqrt n-1$, every longest cycle of $G$
has a chord. The same conclusion holds for $n\ge5$ and
$\delta(G)\ge\sqrt n$.
\end{cor}
\begin{proof}
Put $d=\delta(G)$. The inequality $d>\sqrt n-1$ gives $n<(d+1)^2$, so
Theorem~\ref{main} gives the first assertion. The remaining case
of the second assertion is $d=3$ and $5\le n\le9$.
Suppose $C$ is a chordless longest cycle. Its length $c$ is at least
four, since an end of a longest path has at least three neighbours on the path. Every cycle vertex has an outside neighbour.
If there are $k$ components off $C$, then $k(k-1)\ge c$ by
Lemma~\ref{exchange} below, so $k\ge3$. As $n-c\le5$, some component
is a singleton. Its three or more nonconsecutive neighbours force
$c\ge6$. Hence $c=6$ and all three components are singletons.
Each meets an alternating triple of $C_6$. Both triples must occur to
cover $C$. Choosing one singleton of each type gives the same ordered
pair on three directed edges, contrary to Lemma~\ref{exchange}.
\end{proof}

\paragraph{Proof outline.}
When $c(G)<2d$, a fan theorem bounds the number of vertices in the
block of a longest cycle. For $c(G)\ge2d$ the proof splits according
to whether there is an isolated vertex off the cycle. In its absence,
two intervals of successors can be placed on one line. The resulting
edge bound first controls the orders of outside components and then
bounds their total contribution to the degrees on the cycle.
If there is an isolated vertex $x$, its neighbours
divide the cycle into gaps. When a gap has length greater than two,
the second vertex in it needs outside neighbours distinct from $x$.
Counting $x$ separately gives a strict bound on the total excess
of the gap lengths over two. Applying the ear inequalities in both
orientations then forces all gaps to have length two.

\section{Exchanges and attachment counts}\label{prelim}
Fix a graph as in Theorem~\ref{main} and an induced longest cycle $C$.
Write $c=|V(C)|$ and $R=n-c$. We have $c\ge d+1$, since the neighbours
of an end of a longest path all lie on that path and the farthest has
distance at least $d$ along it. Orient $C$. Write $v^{+i}$ for the
$i$th successor of $v$ and $v^{-i}$ for its $i$th predecessor. Use
$v^+=v^{+1}$ and apply the same shifts to sets. Write $aCb$ for the forward arc, and $|P|$ for the number of
edges of a path $P$.

Let $\HH$ be the family of components of $G-V(C)$. For $H\in\HH$, set
\[
\begin{aligned}
  h&=\ord H, & A_H&=N_G(V(H))\cap V(C), & t&=|A_H|,\\
  && S_H&=\{v\in A_H: |N_G(v)\cap V(H)|\ge2\}, & s&=|S_H|.
\end{aligned}
\]
Use subscripts on $h,t,s$ when necessary. Call the vertices of $A_H$
attachments, and those of $S_H$ rich in $H$. An $H$-ear is a path with distinct
ends on $C$ and at least one internal vertex, all its internal vertices
being in $H$. Any two attachments admit an ear, of length at least
three if one of them is rich. Put
\[
 N^*(v)=N_G(v)\setminus V(C),\qquad
 \NN(v)=\{H:v\in A_H\},\qquad W(v)=\sum_{H\in\NN(v)}h_H
 \quad (v\in V(C)).
\]
Since $C$ is induced, $W(v)\ge |N^*(v)|\ge d-2$.
For $x$ outside $C$, put $N_C(x)=N_G(x)\cap V(C)$. Write $d_H(x)$
for the degree of $x$ in $H$.

The following observation uses only the maximal length of $C$ and
thus also applies inside the block containing $C$.

\begin{lemma}\label{exchange}
Both arcs between the ends of an ear have length at least that of the
ear. If $a,x,b,y$ occur in this order around $C$ and $P,Q$ are ears
joining $a,b$ and $x,y$, respectively, with disjoint interiors, then
\begin{equation}\label{ex}
 |P|+|Q|\le \min\{|aCx|+|bCy|,\ |xCb|+|yCa|\}.
\end{equation}
In particular, attachments of one component are nonconsecutive, and an
ordered pair of components meeting the two ends of a directed edge of
$C$ in that order occurs on at most one edge.
\end{lemma}
\begin{proof}
An ear can replace either arc. For the first sum in \eqref{ex} retain
$xCb$ and $yCa$, traversing the former backwards, and join these arcs
by $P,Q$. The two retained arcs are disjoint and the ears have disjoint
interiors off $C$. The other choice of retained arcs gives the second
sum. Both resulting cycles have length at most $c$. If an ordered pair
recurs, its components are distinct by nonconsecutiveness, and two
ears of total length at least four would replace two edges.
\end{proof}

\begin{lemma}\label{reserve}
For $t\ge2$, the $t+s$ positions of $A_H^+\cup S_H^{+2}$ are distinct,
avoid $A_H$, and meet pairwise disjoint families of components. Thus
\begin{equation}\label{ts}
 h+(t+s)(d-2)\le R,\qquad
 d_H(x)+d_H(y)\ge 2d-t-s\quad(x\ne y\text{ in }H).
\end{equation}
The first inequality with $s$ omitted holds also for $t=1$.
\end{lemma}
\begin{proof}
The first one or two positions after each attachment lie strictly
inside its gap by Lemma~\ref{exchange}. Two positions in one gap are
consecutive. For two gaps, a common component would yield a second
ear in \eqref{ex}. Two first successors delete only two edges. If a
second successor occurs, we may choose an $H$-ear of length at least
three and at most four edges are deleted. Both alternatives are impossible.
The degree sum follows because a nonrich attachment sees at most one
of $x,y$, and a rich one at most two.
\end{proof}

\begin{lemma}\label{shift}
Suppose every two distinct vertices of a nonempty set $A\subset V(C)$
have a common neighbour off $C$. The sets $N^*(v)$ for $v\in A^+$
are pairwise disjoint and avoid the union of the outside neighbourhoods
of $A^{+2}$. In particular,
\begin{equation}\label{un}
 R\ge |A|(d-2)+\left|\bigcup_{w\in A^{+2}}N^*(w)\right|
 \ge (|A|+1)(d-2).
\end{equation}
If $A=N_C(x)$ for a singleton component $\{x\}$, no component
meeting $A^+$ meets $A^{+2}$.
\end{lemma}
\begin{proof}
For distinct $a,b\in A$, use a common neighbour of $a,b$ to make a
two-edge ear. A common outside neighbour of $a^+$ and $b^{+j}$,
$j=1,2$, would be different, since $a,a^+$ are consecutive.
The two ears would replace only $1+j$ edges in \eqref{ex}. If
$b^{+2}=a$ or if $a=b$ and $j=2$, the two positions in question
are consecutive, which also excludes a common neighbour. These cover
the boundary cases since $A$ has no consecutive vertices. When $x$
is isolated off $C$, any component meeting $a^+$ is different from
$\{x\}$, so an ear in that component gives the same contradiction.
\end{proof}

We shall use the following theorem. An $(H,C)$-fan consists of at least
two paths from one vertex of $H$ to distinct vertices of $C$, pairwise
disjoint except at their common origin and lying in $H$ until their
last vertices.
\begin{theorem}[Li and Ning {\cite[Theorem 2.1]{li}}]\label{fan}
Let $B$ be 2-connected, let $C$ be a cycle of $B$ and let $H$ be a
component of $B-V(C)$. If at least $(\ord H+1)/2$ vertices of $H$ have
degree at least $k$ in $B$, then there is an $(H,C)$-fan with at least
$k$ edges in total.
\end{theorem}
\paragraph{Spanning paths and cycles.}
For clarity, the two elementary Hamiltonicity criteria used below
can be seen from the following argument. If nonadjacent vertices $x,y$
in an $h$-vertex graph have degree sum at least $h$, adding $xy$
preserves Hamiltonicity in both directions. Indeed, on a spanning
path $x=v_1,\ldots,v_h=y$ there must be an index $i$ with
$xv_{i+1},yv_i$ both edges, by counting indices in $[1,h-1]$.
These edges close the cycle
$v_1v_2\cdots v_i v_h v_{h-1}\cdots v_{i+1}v_1$.
Adding all missing edges proves
the Hamilton cycle criterion for $h\ge3$. With degree sums at least
$h+1$, first adjoin a new vertex adjacent just to the two prescribed
ends and complete the original graph by the same argument. Removing
the new vertex from a Hamilton cycle gives a spanning path between
the prescribed ends in the original graph.

\section{Short longest cycles}\label{short}
\begin{prop}\label{shortprop}
If $c<2d$, then $G\cong F_d$.
\end{prop}
\begin{proof}
Let $B$ be the block containing $C$, $X=V(B)\setminus V(C)$, $r=|X|$ and
$c=d+1+p$. Call a vertex full if its degree in $B$ is at least $d$.
Let $a,b$ count the nonfull vertices on $C$ and in $X$, respectively,
and let $f=c-a$. Each component of $G-V(B)$ with a neighbour in $B$ has just one
attachment in $B$ by maximality of the block, so it has order at least $d$.
Each nonfull vertex needs a different such component. Hence
\begin{equation}\label{shortbudget}
 c+r+d(a+b)\le M_d,\qquad r\le2b,\qquad r\le2d-2.
\end{equation}
For the second bound, any fan from a component $H$ of $B-V(C)$
with path lengths $l_i$ in cyclic order satisfies
$c\ge\sum_i(l_i+l_{i+1})=2\sum_i l_i$ by the ear bound.
Since $c<2d$, Theorem~\ref{fan} gives $|V(H)|\le2b_H$, where $b_H$
counts its nonfull vertices. Summing yields $r\le2b$.
If $r\ge2d-1$, then $b\ge d$ and $r+db\ge d^2+2d-1>M_d-c$.

Suppose $f>0$. Then $r\ge d-2$ and \eqref{shortbudget} yields
\[
 f\ge b+p+\ceil{(r+3-d+p)/d}\ge b+p+1\ge d/2+p.
\]
As $3f>c$, some three consecutive vertices include two full vertices.
These three vertices send at least $2(d-2)$ edges to $X$ but at most
$2b_H$ to each component $H$. Indeed, a single position sends at most $|V(H)|$ edges, and if
two meet $H$ they are the outer positions and use the same sole
neighbour by the distance-two restriction. Thus $b\ge d-2$,
$f\ge d-1+p$, $a\le2$ and $2f>c$. Hence two full vertices are
consecutive. They have disjoint neighbourhoods in $X$ by the ear
bound, so $r\ge2(d-2)$.

If $a\le1$, there are four consecutive full vertices since $c\ge5$.
The first and third or the second and fourth have disjoint
neighbourhoods in $X$. Otherwise the common neighbours for the two
pairs would be distinct by nonconsecutiveness and give crossing
two-edge ears violating \eqref{ex}. Together with
the intervening vertex this gives $3(d-2)\le r\le2d-2$, hence
$d=4$, $r=6$. Now \eqref{shortbudget} forces $a=0$, $b=3$.
Since $r=2b$, equality holds in $|V(H)|\le2b_H$ for every
component. All have even order, so there are at most three. By ordered-pair uniqueness, $c\le3\cdot2=6$.

If $a=2$, then $r+db\le d^2-3-p$. Were $b\ge d-1$, we would
have $r+db\ge2(d-2)+d(d-1)>d^2-3-p$. Thus $b=d-2$ and
$2(d-2)\le r\le2b$ forces $r=2b$. Again each component has even order.
Three consecutive full vertices would send at least $3(d-2)>2b$ edges
to $X$, so $c\le3a=6$.

In both cases each component of $B-V(C)$ has at least two vertices
and at least two attachments by 2-connectivity. On a cycle of length
at most six the only possible triple of nonconsecutive attachments
is an alternating triple. In this case, or with just two attachments
at distance two, all contacts use one vertex, which would separate
the rest of the component from $C$. Thus $c=6$ and every component
meets two opposite vertices. The ordered component pair at consecutive
full vertices repeats three steps later, a contradiction.

Hence $a=c$, so \eqref{shortbudget} gives $c=d+1$ and $b=r=0$.
Each cycle vertex needs its own component of order at least $d$.
At most $d-3$ further vertices remain, too few for another component
even if disjoint from the component of $G$ containing $C$.
Each attached $H$ has $d\le h\le2d-3$ and $\delta(H)\ge d-1$,
so a Hamilton cycle in $H$ gives $h\le d+1$. If $h=d+1$, then
$2(d-1)\ge h+1$. A spanning path between two of the attachment's
at least $d-2$ neighbours closes through it to give a cycle of length
$d+2$. Thus $h=d$, and minimum degree makes each $H$ complete
together with its attachment. This gives $F_d$.
\end{proof}

\section{Long cycles without isolated vertices}\label{long}
Throughout this section suppose $c\ge2d$ and every component off $C$
has order at least two. Thus $R\le M_d-2d=d^2+d-2$. We will count
the contributions of each component first on short intervals and then
on all of $C$.

\subsection{Initial bounds}
Put $T=t+s$ for each $H\in\HH$. When $t\ge2$, Lemma~\ref{reserve} and
a count of the edges from $H$ to $C$ give
\begin{equation}\label{local}
 h+T(d-2)\le R,\qquad 2(h-1)\ge 2d-T,\qquad
 h(d+1-h)\le t+(h-1)s .
\end{equation}
Indeed, each vertex of $H$ needs at least $d+1-h$ neighbours on $C$,
and only the $s$ rich attachments can receive more than one edge.
The gaps between consecutive attachments have length at least two,
and a gap starting at a rich attachment has length at least three.
Thus $c\ge 2t+s\ge3T/2$.

\begin{lemma}\label{edgecase}
No component has order two.
\end{lemma}
\begin{proof}
Suppose $H$ is an edge. Its ends each need at least $d-1$ neighbours
on $C$, so $T\ge2d-2$. By \eqref{local} and $c\ge3T/2$,
\[
       M_d\ge 2+(d-\tfrac12)T\ge 2+(2d-1)(d-1).
\]
Thus $(d-1)(d-5)\le0$ and $d\in\{4,5\}$. In both cases
$2+(d-\tfrac12)(2d-1)>M_d$, so $T=2d-2$. Consequently
$c\le M_d-2-(2d-2)(d-2)=12$.

Each end has exactly $d-1$ neighbours on $C$. Label each attachment
by the end or ends it sees. Each of the two single labels occurs
$a=d-1-s$ times and $t=d-1+a$. A gap has length at least three
unless its ends carry the same single label. If $a\ge1$, at most
$a-1$ gaps have both ends bearing a given single label, since the
other label also occurs. Hence
\[
                12\ge c\ge3t-2(a-1)=3(d-1)+a+2 .
\]
It follows that $a\le1$. No two attachments can then have the same
single label. Choosing distinct ends of the edge therefore gives a
three-edge ear for every pair of attachments. This holds for any
component of order two.

We claim $c=12$. For $d=5$ this follows from $c\ge3T/2$. For $d=4$
at least one of the six positions of Lemma~\ref{reserve} meets another
component $K$ of order two. Otherwise $R\ge2+6\cdot3=20$, whereas
$R\le18$. Consider the gap of $H$ containing that position. If $K$
meets $C$ outside the closed gap, the two alternating three-edge ears
give $c\ge12$ by adding the two bounds in \eqref{ex}. Otherwise
at least three attachments of $K$ lie in the gap, so its length is
at least six. At least two other gaps of $H$ each have length at
least three. Again $c\ge12$.

Now $R=2+T(d-2)$, so each of the $T$ selected positions meets a
single component of order $d-2$ and sees all its vertices. Indeed,
the families are disjoint and two components would already have
total order at least four. Since $3\le t\le c/3=4$, number $C$ from zero so that $[0,g]$ is
a gap of $H$ with a rich initial vertex and $3\le g\le4$. If $t=3$
all attachments are rich and we choose a shortest gap. If $t=4$
all gaps have length three and $s=T-t\ge2$.
Position $2$ is therefore selected. Its component is rich at $2$
and cannot meet any other point of $[0,g]$, all within distance two.
For any other attachment $b>g$, take an ear from $2$ to $b$ of
length at least three and a three-edge $H$-ear from $0$ to $g$.
The order $0,2,g,b$ and \eqref{ex} give $6\le2+b-g\le12-6$. This determines at most one $b$, whereas
each vertex of the component needs at least $d-(d-3)=3$ neighbours
on $C$.
\end{proof}

For $t\le1$ we have $h\ge d$ by minimum degree. For $t\ge2$ we claim
\begin{equation}\label{rough}
 T\le d+2,\qquad h\ge\ceil{d/2},\qquad
 h\le d-2\ \Longrightarrow\ T\le d+1.
\end{equation}
Indeed $h\ge3$ by Lemma~\ref{edgecase}, so \eqref{local} gives
$T\le d+3$ since $R\le(d+3)(d-2)+4$.
If $T=d+3$, then $c\ge3T/2$ gives
$3\le h\le M_d-(d+3)(d-\tfrac12)=(d-1)/2$.
It therefore suffices to exclude $T=d+3$ and the case $T=d+2$ with
$h\le d-2$. In both cases $d\ge5$, $3\le h\le d-2$ and $2d-T\ge h$.
Also $s>0$ by \eqref{local}, since $h(d+1-h)=3(d-2)+(h-3)(d-2-h)\ge3(d-2)>d+3$.

By \eqref{ts}, the degree sum of each pair of vertices in $H$ is
at least $h$, so $H$ has a Hamilton cycle. For any two attachments
with a rich end, choose distinct neighbours in $H$. The longer arc
between them on this cycle has length at least $\ceil{h/2}$, giving
an ear of length at least four. Thus $c\ge2t+2s=2T$.
Add the third successor of a rich attachment to the $T$ selected
positions in Lemma~\ref{reserve}. It lies inside its gap. If this successor and a selected position in another gap met a
common component, its ear and an $H$-ear of length at least four
would replace at most $3+2$ edges with at least $4+2$ in \eqref{ex}. Within its own gap it can share a component only with
the first successor. Such a component sends just two edges to the
selected positions, since a rich end would give a three-edge ear
across an arc of length two. This is at most its order.
Thus each component other than $H$ sends at most its order in edges
to the selected positions, and
\[
 n\ge h+(T+1)(d-2)+2T\ge h+(d+3)(d-2)+2(d+2)=h+M_d,
\]
a contradiction. Finally $2(h-1)\ge2d-T\ge d-2$ gives the order
bound in \eqref{rough}.

\subsection{Attachments on a line}
Put $\lambda=\ceil{d/2}$. To count what $H$ contributes to the
$d-2$ neighbours needed at each position, write
\[
 e(H,S)=\sum_{v\in S}\min\{d-2,|N_G(v)\cap V(H)|\}
 \qquad (S\subseteq A_H).
\]
At any position the contributions still sum to at least $d-2$, since
truncating one summand already supplies that much.

Put $u=|S|$ and $j=|S\cap S_H|$. For a nonnegative integer $L$, give
the members of $S$ distinct integer coordinates in $[0,L]$ subject
to the following condition. Every $H$-ear between two of these
vertices has length at most the absolute difference of their coordinates.

Suppose for now that $u\ge2$ and such coordinates exist.
Keep $C$, $H$ and just the edges between $H$ and $S$. Let $B$ be
the block containing $C$ in this graph, $Y=V(H)\cap V(B)$ and $m=|Y|$.
Every edge from $H$ to $S$ extends to an ear ending at another member
of $S$, so its end in $H$ belongs to $Y$. Each component of $H-Y$,
called a branch, meets just one vertex of $Y$, its root, by block
maximality. Thus $H[Y]$ is connected, as a simple path between its
vertices cannot leave $Y$ and return.

Let $b$ count the distinct roots and $q$ the nonroots in $Y$ of
degree at most $L$ in $B$. Then
\begin{equation}\label{core}
 b+q\ge\ceil{m/2},\qquad
 q\ge2\ \Longrightarrow\ 2(d-L)\le T-u-j.
\end{equation}
Indeed, order the ends of a fan from $Y$ to $C$ in $B$ by coordinate.
For each successive pair the two path lengths sum to at most the
coordinate difference. Summing counts each path at least once,
so the fan has at most $L$ edges, even if it consists of just two paths. Since $Y$ induces a component of
$B-V(C)$, Theorem~\ref{fan} with $k=L+1$ gives the first bound.
Each of the $q$ nonroots needs at least $d-L$ neighbours in
$A_H\setminus S$. Two vertices of $H$ see there at most
$(t-u)+(s-j)=T-u-j$ neighbours counted with multiplicity, proving
the second bound. A vertex in a branch of order $z$ has at most
$z$ neighbours in $H$, including its root, and all its cycle
neighbours lie in $A_H\setminus S$. Hence
\begin{equation}\label{branch}
\begin{aligned}
 z&\ge d-t+u,\\
 q\ge1&\ \Longrightarrow\ z\ge2d-L-T+u+j,\\
 z\ge2&\ \Longrightarrow\ 2(d-z)\le T-u-j .
\end{aligned}
\end{equation}
For the second bound, a branch vertex and one of the $q$ nonroots
need at least $(d-z)+(d-L)$ neighbours in $A_H\setminus S$, counted
with multiplicity. For the third, use two vertices in the branch.
In either case at most $T-u-j$ such incidences are available.

\begin{lemma}\label{line}
Suppose $S\subseteq A_H$ admits coordinates as above with $L\le\lambda$.
If $L<\lambda$ or $T\le d$, then $e(H,S)\le h$. The inequality
is strict if $h\ge d-1$ and $T\le d$.
\end{lemma}
\begin{proof}
For $u\le1$ the contribution is at most $\min\{h,d-2\}$. If $j=0$,
the spacing gives $e(H,S)=u\le\ceil{(\lambda+1)/2}\le\lambda\le h$,
and $\lambda<d-1$. Thus suppose $u\ge2$ and $j\ge1$, so $m\ge2$.
Put $k=d-L$ and $\varepsilon=d+2-T\ge0$.

We have $2L+T\le2d+1$. Indeed, if $L<\lambda$ use $2L\le d-1$
and $T\le d+2$, and otherwise use $2L\le d+1$ and $T\le d$.
By \eqref{core}, $q\ge2$ would give $2L+T\ge2d+u+j\ge2d+3$.
Thus $q\le1$. Also $b\ge1$, for otherwise $m=h\ge3$, contradicting
$b+q\ge\ceil{m/2}$. Rich positions are at least three units apart,
so $3(j-1)\le L\le k+1$, whence $k\ge2(j-1)$.

For every branch the first two bounds in \eqref{branch} imply
\[
                  z\ge2(j-1)+u-j+\varepsilon+qk .
\]
For $q=0$ use $d-t+u=s-2+\varepsilon+u$ and $s\ge j$.
For $q=1$ the second bound is exactly $k-2+\varepsilon+u+j$.
Count one branch per root. Since $bqk\ge2q(j-1)$, we get
\[
 \begin{aligned}
 h&\ge m+2(b+q)(j-1)+b(u-j+\varepsilon)\\
  &\ge mj+u-j+b\varepsilon\ge e(H,S)+b\varepsilon .
 \end{aligned}
\]
Here $2(b+q)\ge m$, and each of the $j$ rich positions sees at most
$m$ vertices, while each other position sees just one. For $T\le d$
we have $\varepsilon\ge2$, proving strictness in this case.
\end{proof}

\subsection{Component orders and the final count}
\begin{lemma}\label{minimum}
Every component has order at least $d-1$, and $T\le d$ for $t\ge2$.
\end{lemma}
\begin{proof}
Choose a smallest component $H$ and suppose $3\le h\le d-2$.
Then $d\ge5$, $t\ge2$ and $T\le d+1$ by \eqref{rough}.
Hence $2(h-1)\ge d-1$, so $3\le r:=d+1-h\le h$.
By \eqref{ts} every pair in $H$ has degree sum at least $d-1>h$.
Thus a spanning path gives an ear of length $h+1$ for every pair
with a rich end. Also $s\ge r$, since otherwise \eqref{local} gives
$T\ge hr-(h-2)(r-1)=d+r-1>d+1$.
Choose $r$ rich attachments and in each following gap select its
first $\ell=\ceil{(h+2)/2}\le\lambda$ interior positions.
Write $I$ for their union. All $r$ gaps have length at least $h+1$.

For each $K\ne H$ we claim $e(K,A_K\cap I)\le h_K$.
If all its selected contacts lie in a single interval, subtract one
from their offsets to get coordinates in $[0,\ell-1]$. Since
$\ell-1<\lambda$, the arc bound and
Lemma~\ref{line} apply. For contacts at offsets $i,j$ in distinct
intervals, \eqref{ex} gives $h+3\le i+j\le2\ell\le h+3$.
Thus if $K$ meets two or more of the chosen intervals, pairing
each contact with one in a different interval forces both offsets
to equal $\ell$. Neither contact can be rich in $K$, since a
three-edge $K$-ear would contradict $i+j\le h+3$. Thus $K$ contributes
at most one per interval, in total at most $r\le h\le h_K$ by minimality.
Summing gives $R\ge h+r\ell(d-2)$. Hence
\[
 n\ge h+r(h+1)+r\ell(d-2)\ge h-r+\tfrac12dr(h+2)\ge\tfrac32d^2,
\]
where $r(h+2)-3d=(r-3)(d-r)\ge0$. For $d\ge6$ this exceeds
$M_d$, since $3d^2-2M_d=d(d-6)+4>0$.
For $d=5$, $h=r=\ell=3$ and the first inequality gives $n\ge42>38$.

We now have $W(v)\ge d-1$ on $C$. For any $H$ with $t\ge2$,
Lemma~\ref{reserve} gives $(T+1)(d-1)\le R\le(d+2)(d-1)$.
If $T=d+1$, equality forces $c=2d$ and $h=d-1$. Since
$h(d+1-h)=2(d-1)>d+1$, \eqref{local} gives $s>0$. The degree sum
of each pair in $H$ is at least $2d-T=h$.
As in the proof of \eqref{rough}, a Hamilton cycle gives $c\ge2T>2d$, a contradiction.
\end{proof}

\begin{lemma}\label{partner}
Put $w=\lambda+1$. If $t\ge2$, each $a\in A_H$ has a partner
$b\in A_H\setminus\{a\}$ such that all $H$-ears between them have
length at most $w$. Consequently $h\ge d$ for every component, and
$T\le d-1$ for $t\ge2$.
\end{lemma}
\begin{proof}
Suppose $a$ has no such partner. Then to each other attachment there
is an $H$-ear from $a$ of length at least $w+1$.
Let $b$ immediately precede $a$ among the attachments. The gaps on both sides of $a$ have length
at least $w+1$. Thus the first $w$ positions after each of $a,b$
form disjoint intervals avoiding $A_H$. Denote their union by $I$.
Assign $a^{+i}$ coordinate $w+1-i$ and $b^{+j}$ coordinate $j$.
For any $K\ne H$ the arc bound controls its ears within either interval.
For a $K$-ear $P$ between the two intervals, using an $H$-ear of length
at least $w+1$ from $a$ to $b$ in \eqref{ex} yields
\[
                 |P|\le i+j-(w+1)=j-(w+1-i).
\]
Thus the coordinates occupied by any one $K$ are distinct.
Subtracting one puts them in $[0,\lambda]$ and preserves all
differences. By Lemmas~\ref{line} and \ref{minimum}, each component
meeting $I$ contributes at most $h_K-1$. No component meets two of
the four positions with original coordinates $1$ or $2$, since that
would force an ear of length at most one. All four need neighbours,
so at least four distinct components contribute. Hence
\[
 R\ge h+2w(d-2)+4\ge d-1+(d+2)(d-2)+4=d^2+d-1,
\]
a contradiction. If $h=d-1$, then $t\ge2$ and $s>0$ by
\eqref{local} and $T\le d$. Each pair in $H$ has degree sum at least
$d>h$. A rich attachment therefore admits an ear of length
$h+1=d>w$ to every other attachment, contradicting the partner
property. Thus $h\ge d$ for all components, and
$h+dT\le R$ by Lemma~\ref{reserve} gives $T\le d-1$ for $t\ge2$.
\end{proof}

\begin{prop}\label{noiso}
If $c\ge2d$, then $G-V(C)$ has an isolated vertex.
\end{prop}
\begin{proof}
Continue with the contrary assumption. Put $\rho=2(d-1)/(d+3)$.
We show $e(H,A_H)\le\rho h$ for each $H$. For $t\le1$ or $s=0$,
$e(H,A_H)\le d-1\le\rho h$ by Lemma~\ref{partner}. Otherwise take
an attachment $v$ with the largest number $a\ge2$ of neighbours in $H$.
Then $e(H,A_H)\le t-s+as\le aT/2$, since $(a-2)(t-s)\ge0$.

Apply \eqref{core} and \eqref{branch} to $v$ and its partner, with
coordinates $0,w$. Here $u=2$, $j\ge1$ and $m\ge a$. If $q\ge2$,
then $T\ge2(d-w)+3\ge d$, impossible. Thus $b\ge\ceil{m/2}-1$.
Each branch has order $z\ge d-t+2\ge2$, so
$2(d-z)\le T-2-j\le d-4$, giving $z\ge(d+4)/2$.
If at most one nonroot lies in $Y$, then $b\ge m-1\ge m/2$ and
$h\ge m+m(d+4)/4$. Otherwise two nonroots have degrees in $H$ at
most $m-1$ and degree sum at least $2d-T\ge d+1$. Thus
$2m\ge d+3$, so $5m\ge2(d+4)$ and
\[
        h\ge m+(m-2)(d+4)/4\ge m(d+3)/4.
\]
In either case $e(H,A_H)\le m(d-1)/2\le\rho h$. Summing gives
\[
 2d(d-2)\le c(d-2)\le\sum_{H\in\HH} e(H,A_H)
        \le \rho(d^2+d-2)<2d(d-2),
\]
since
$d(d-2)(d+3)-(d-1)(d^2+d-2)=d(d-3)-2\ge2$
for every $d\ge4$.
\end{proof}

\section{A singleton component outside the cycle}\label{iso}
\begin{prop}\label{singleton}
If $G-V(C)$ has an isolated vertex, then $G\cong J_d$.
\end{prop}
\begin{proof}
Let $\{x\}$ be a component of $G-V(C)$ and let
$A=N_C(x)=\{a_1,\ldots,a_t\}$ in cyclic order. Use indices modulo $t$
and put
\[
 g_i=|a_iCa_{i+1}|,\qquad v_i=a_i^+,\qquad w_i=W(v_i),\qquad
 D=c-2t=\sum_i(g_i-2).
\]
Thus $t\ge d$ and $g_i\ge2$. Remove from $G-V(C)$ all components that have a neighbour in
$A^+$. Denote the remaining vertex set by
\[
 U=V(G)\setminus\left(V(C)\cup
       \bigcup_{i=1}^t\ \bigcup_{K\in\NN(v_i)} V(K)\right).
\] By
Lemmas~\ref{exchange} and \ref{shift}, the families of components at
the $v_i$ are disjoint, $x\in U$, and $N^*(a_i^{+2})\subseteq U$ for
each $i$. In particular, $|U|\ge d-2$. Write $\eta=|U|-(d-2)$.

Call $i$ deficient if $w_i<d$ and let $q$ count these indices.
Since $n=2t+D+\sum_i w_i+d-2+\eta\le M_d$ and $w_i\ge d-2$, we have
\begin{equation}\label{budget}
 D+\eta+(d+2)(t-d)\le\sum_i(d-w_i)\le2q.
\end{equation}
If $D=0$, then $A^{+2}=A$ and $V(C)=A\cup A^+$. Each component
meeting $A^+$ has just one attachment, so it has order at least $d$.
Thus $q=0$ and \eqref{budget} forces $t=d$, $\eta=0$ and $w_i=d$
for every $i$. Each $v_i$ has one component of order $d$, which
forms a clique with $v_i$ by minimum degree. Each member of $A$
needs $d-2$ outside neighbours and so sees all of $U$. An edge in
$U$ would give a three-edge ear across a gap of length two.
Thus $U$ is independent and $G\cong J_d$.

Assume henceforth that $D>0$. By \eqref{budget}, $q\ge1$.
We shall show that every deficient
index has $g_i\ge3$ and then use \eqref{budget} to rule out this
possibility as well.

\paragraph{Vertices left outside the counted components.}
If $g_i\ge3$, then $a_i^{+2}\notin A$. Its outside neighbours lie in
$U$ and exclude $x$. Counting $x$ in addition to these neighbours gives
$|U|\ge1+(d-2)$, so $\eta\ge1$. Let $\ell$ count the gaps of length
three. In each such gap $a_i^{+2}=a_{i+1}^{-1}$. These $\ell$ vertices
have pairwise disjoint outside neighbourhoods by Lemma~\ref{shift}
in reverse, all contained in $U\setminus\{x\}$. Consequently
\begin{equation}\label{extra}
 \eta\ge\ell,\qquad
 \eta=\ell\ \Longrightarrow\ \eta=\ell=1 .
\end{equation}
Indeed, for $\ell\ge1$ we have $\eta\ge1+(\ell-1)(d-2)$, and $d\ge4$.

We claim that
\begin{equation}\label{excess}
                  D\le2d-2,\qquad D+\ell<2d .
\end{equation}
Since $q\le t$, \eqref{budget} gives $D+\eta\le2d-d(t-d)$.
Since $\eta\ge1$, the only possibility with $D>2d-2$ is $D=2d-1$, $t=d$.
Then $c=4d-1$ is odd and $R\le d^2-d-1$.
For any $d$-set $B$ on $C$ whose outside neighbourhoods intersect
pairwise, \eqref{un} gives
\[
 \left|\bigcup_{v\in B^{+2}}N^*(v)\right|
 \le R-d(d-2)\le d-1<2(d-2).
\]
Each neighbourhood has size at least $d-2$, so the neighbourhoods
at $B^{+2}$ also intersect pairwise. Starting with $A$, whose members
all see $x$, repeat this step $(c+1)/2$ times. The total shift is
$c+1$, so the neighbourhoods at $A^+$ intersect pairwise, contrary
to Lemma~\ref{shift}. The first bound follows. For the second,
$D+\ell\le D+\eta\le2d$, and equality would give $\ell=\eta=1$
by \eqref{extra}, forcing $D=2d-1$.

\paragraph{Paths from a deficient position.}
Fix a deficient $i$. Choose a component $K$ meeting $v_i$ and,
from a fixed neighbour of $v_i$ in $K$, take a longest path in $K$
with that initial vertex. Let $p$ be its number of vertices and $y$
its last vertex. Then $1\le p\le w_i\le d-1$. Every neighbour of $y$
in $K$ lies on the path. Hence
\[
 T=N_C(y)\setminus\{v_i\},\qquad |T|\ge d-p\ge1 .
\]
Each $u\in T$ is joined to $v_i$ by an ear of length $p+1$.
Assign $u$ to the unique half-open gap $(a_j,a_{j+1}]$ containing it.
We have
\begin{equation}\label{offset}
                         |a_jCu|\ge p+2 .
\end{equation}
For $j=i$ this is the arc bound from $v_i$. Otherwise $u\ne a_i$
since $a_i,v_i$ are consecutive. The order is $a_i,v_i,a_j,u$, and
the ear $a_i x a_j$ is internally disjoint from the ear through $K$.
Thus \eqref{ex} gives $1+|a_jCu|\ge2+(p+1)$.

\paragraph{A gap of length two cannot be deficient.}
Suppose $g_i=2$. The same $v_i$ is a first successor in either
orientation, so \eqref{offset} holds in both directions with the
same path and set $T$. Put $e=|T\cap A|$ and $r=|T\setminus A|$.
Let $b$ be the number of closed gaps meeting $T$, and let $m$ count
those containing an interior point of $T$. We claim $b\ge e+1$.
Indeed, if $e>0$, the points in $T\cap A$ form a proper subset of
$A$ since $a_i\notin T$. Each maximal run of $k$ such points touches
$k+1$ gaps, and different runs touch disjoint sets of gaps. If $e=0$,
then $m\ge1$.

A gap containing $r'>0$ interior points of $T$ has length at least
$2(p+2)+2(r'-1)$ by \eqref{offset} in both directions and
nonconsecutiveness. Its contribution to $D$ is at least $2r'+2p$.
A gap meeting $T$ only at an endpoint or at both endpoints has
length at least $p+2$, so it contributes at least $p$ to $D$ and
at least two to $D+\ell$ (a gap of length three contributes one to
each of $D$ and $\ell$). Summing over the $m$ and $b-m$ gaps gives
\begin{equation}\label{touch}
                 D\ge2r+p(b+m),\qquad D+\ell\ge2r+2b .
\end{equation}
For $p=1$, the second inequality gives $D+\ell\ge2|T|+2\ge2d$, contrary to
\eqref{excess}. Thus $p\ge2$. If $e=0$, then $b=m\ge1$ and
$D\ge2|T|+2p\ge2d$. For $e\ge1$ the first bound in \eqref{touch}
gives
\[
 \begin{aligned}
 2d-2\ge D &\ge 2r+p(e+1+m)\\
           &= 2|T|+2p-2+(p-2)(e-1)+pm\\
           &\ge 2d-2+(p-2)(e-1)+pm .
 \end{aligned}
\]
Thus $D=2d-2$, $m=r=0$, $e=d-p$ and $(p-2)(e-1)=0$.
As $D+\eta\ge2d-1$ and $D+\eta\le2d-d(t-d)$, we have
$t=d$. Hence $c=4d-2$ and $R\le d^2-d$.

If $p=2$, connectedness and maximality of the path imply that $K$
is a star centred at the initial vertex. Otherwise a neighbour of
that vertex could be followed by a third vertex. Two leaves, or the
ends if $K$ is a single edge, each have at least $d-1$ neighbours
on $C$. Hence $t_K+s_K\ge2(d-1)$ and Lemma~\ref{reserve} gives
\[
 R\ge2+2(d-1)(d-2)=d^2-d+(d-2)(d-3)>d^2-d.
\]
We conclude that $p>2$, so $e=1$ and $p=d-1$. The sole point of
$T$ belongs to $A$. By \eqref{offset} its two incident gaps have
length at least $d+1$ each. They exhaust $D=2d-2$, leaving $d-2$
gaps of length two. The argument applies to \emph{any} deficient
gap of length two, so each such gap has weight at least $p=d-1$.
The same bound holds for nondeficient gaps. The other two gaps
have weight at least $d-2$. Consequently
\[
 2d-1\le D+\eta\le\sum_i(d-w_i)\le (d-2)+4=d+2,
\]
a contradiction for $d\ge4$.

\paragraph{The remaining gaps.}
Let $z$ count the gaps of length at least three. We have $q\le z$
and $D\ge2z-\ell$. Using \eqref{budget} and \eqref{extra}, we obtain
\[
 2z\ge2q\ge D+\eta+(d+2)(t-d)\ge2z-\ell+\eta+(d+2)(t-d)\ge2z .
\]
Hence $t=d$, $q=z$, $\ell=\eta=1$ and $D=2z-1$. Every gap of
length greater than three must therefore have length four.

The second vertex after the start of the unique three-edge gap
lies in $A^{-1}$. The midpoint of any four-edge gap lies in $A^{-2}$.
Their outside neighbourhoods are disjoint by Lemma~\ref{shift}
in reverse. Both neighbourhoods lie in $U\setminus\{x\}$ since the two positions
belong to $A^{+2}\setminus A$. This would imply
$d-2=|U\setminus\{x\}|\ge2(d-2)$. Thus no four-edge gap exists.
Only the three-edge gap is deficient. For it, \eqref{offset} allows
only its terminal vertex as a point of $T$, and requires $p=1$.
This contradicts $|T|\ge d-1$. We have excluded $D>0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Fix a chordless longest cycle $C$. If $c<2d$, then
Proposition~\ref{shortprop} gives $G\cong F_d$. If $c\ge2d$,
Proposition~\ref{noiso} supplies a singleton component of $G-V(C)$
and Proposition~\ref{singleton} yields $G\cong J_d$. Both graphs
attain the stated orders by the constructions in Section~1.
\end{proof}

\section*{Acknowledgements}
% Complete the two grant numbers and add the funder names before submission.
\noindent Fuhong Ma is supported by the National Natural Science Foundation of China (Grant number 12401458) and Shandong Provincial Natural Science Foundation (Grant number ZR2024QA239).

\section*{Declaration of AI Use}

During the preparation of this manuscript, the authors used 
ChatGPT (OpenAI) to assist with mathematical reasoning, 
proof refinement, and language editing. The authors critically 
reviewed the AI-generated content and independently verified 
parts of the mathematical arguments. The authors take full 
responsibility for the final content and conclusions of 
the manuscript.

\end{document}